\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[At most four leaves]{At most four leaves for a spatial\\ hull volume maximizer}
\begin{abstract}
We show that the supremum of convex hull volume among
compact connected sets of length one in three dimensions
is attained by a tree with at most four leaves. Its edges
are rectifiable arcs with unit tangent of bounded variation.
All junctions are trivalent with angles of $120^\circ$,
and the segment between each two leaves lies on the hull
boundary. The argument chooses finite optimal trees by
a secondary maximization. Two leaves must occur together
on a triangle of every chosen hull triangulation, since
otherwise a transfer of length has an affine lower bound
and improves the secondary objective. Planarity then bounds
the number of leaves independently of the subdivision.
\end{abstract}
\maketitle

\section{The global problem}
For a compact connected $E\subset\R^3$ put
$W(E)=6\vol_3(\conv E)$. Consider
\[
          M=\sup\{W(E):\mathcal H^1(E)\le1\}.
\]
This is the spatial connected-set problem of \cite[II.4]{K}.
The path problem differs in requiring a single rectifiable
traversal of length at most one. A one-turn helix gives
$M\ge1/(3\sqrt3\pi)$, using the curve
$(\cos t,\sin t,t/\sqrt2)$ for $0\le t\le2\pi$ scaled
to unit length \cite{V}. The actual value of $M$ remains
undetermined.

\begin{theorem}\label{main}
There is a maximizer for $M$ which is an embedded tree of
total length one of one of the following types.
\begin{enumerate}
\item A single arc.
\item Three arcs meeting at one junction.
\item Two junctions joined by an arc, with two further
arcs at each junction.
\end{enumerate}
Each arc has unit tangent of bounded variation in arclength.
All junction angles are $120^\circ$. Each pair of leaves
belongs to a common supporting plane of the hull.
\end{theorem}
Here an arc may curve and the segment between leaves need
not be in the tree. The theorem is an existence statement
with a choice of maximizer. It gives no bound on the number
of straight pieces required for finite approximation.

\section{Selecting a finite optimizer}
For $n\ge4$ take abstract trees with at most $n$ vertices
realized by straight edges. Allow arbitrary intersections.
Constrain the sum of edge lengths to be at most one and
maximize $W$, obtaining $M_n$. A maximum exists by compactness
after anchoring one vertex. The numbers $M_n$ are nondecreasing
and positive by a nondegenerate tetrahedron, and the length
constraint is tight by scaling. Among maximizers, maximize
the sum of squared edge lengths. Contract any zero edges,
which leaves this secondary value unchanged.

Every leaf is the sole label at an extreme point of the hull.
Otherwise removing its edge and scaling up strictly improves
volume. Fix a triangulation of the boundary using only
extreme points. At each extreme point use one vertex label.
The signed sum of cone determinants with a fixed interior
apex gives $M_n$. Under arbitrary sufficiently small vertex
motions it gives a lower bound on the new $W$. Indeed the
original cones over the triangles are nondegenerate and
fill the polytope. The piecewise affine displacement on
this fixed triangulation of the solid has Lipschitz constant
less than one for sufficiently small displacements, since
there are finitely many simplices and the domain is convex.
Adding it to the identity is injective and preserves
orientation. The new simplices lie in the new hull, as the
fixed apex remains inside. This proof allows nonsimplicial
original faces and unused labels.

\begin{lemma}\label{clique}
Any two leaves are joined by an edge of the triangulation.
\end{lemma}
\begin{proof}
Increase one terminal edge length $x$ by $t$ and decrease
the other length $y$ by $t$, holding directions fixed and
moving just the two leaves. For small signed $t$ this is
admissible. The determinant lower bound has the form
\[
                         M_n+a t-b t^2 .
\]
Thus $a=0$ and $b\ge0$. If $b=0$ then both signs still
give global maximizers. But the sum of the secondary
changes for $t$ and $-t$ is $4t^2>0$. Therefore $b>0$.
A mixed term can arise only from a triangle containing
both moved vertices.
\end{proof}

Consequently the leaves span a complete subgraph in a
planar graph, so there are at most four. In fact if the
two leaves lie on one polygonal facet they must be adjacent
in that polygon, since a diagonal can be avoided by another
triangulation. Suppressing degree-two vertices now gives
at most two junctions and five arcs by the tree degree sum.

\section{Uniform control of the tangents}
Write $S_n$ for hull surface area. For a vertex $i$ let
$G_i$ be the gradient of the selected determinant sum.
Differentiating the incident triangles gives
\[
       G_i=\sum_{F\ni i}2|F|\,n_F,\qquad
       \sum_i |G_i|\le6S_n
\]
with $n_F$ the outer unit normal, $|F|$ triangle area
and unused labels assigned gradient zero. To see the
formula, in the cross product of two side vectors at $i$
the terms involving $i$ telescope around its link.

Write $L$ for the sum of edge lengths. The determinant
sum divided by $L^3$ has a local maximum at the chosen
realization by the lower bound and scaling. Since all
edges have positive length it follows that
\begin{equation}\label{pressure}
               G_i=3M_n\sum_{j\sim i}\frac{x_i-x_j}{|x_i-x_j|}.
\end{equation}
In particular at degree two, $|G_i|/(3M_n)$ equals the
Euclidean size of the jump of the oriented unit tangent.
At a leaf it is one. If $l_n$ denotes leaf count, then
\[
       l_n+\sum_{\rm arcs}\operatorname{Var}(\tau)
                           \le 2S_n/M_n .
\]
For a simple uniform bound the hull lies in a unit ball
and $S_n\le4\pi$. Indeed projection in a unit direction
has area half the sum of the areas weighted by absolute
normal components, by the two visible graphs. Averaging
gives $S_n/4$, at most $\pi$. This proves a uniform
variation bound since $M_n\ge M_4>0$.

\section{No loss in passage to a tree of arcs}
One has $M_n\uparrow M$. In one direction the geometric
image has length no greater than the sum of the lengths.
In the other, connect successive points of a finite net
in a given continuum to the preceding tree within the
continuum, using injective rectifiable arcs up to first
contact \cite[Proposition 3.4]{AO}. The new arcs contribute
disjoint lengths after subdivision. Replace them by inscribed
polygonal lines with small mesh preserving junctions.
The tree images converge in Hausdorff distance as net spacing
and mesh tend to zero, so their hull volumes converge.

Pass to a subsequence with fixed suppressed tree and limiting
arc lengths summing to one. Parametrize the arcs at constant
speed on $[0,1]$. After translation and extraction they
converge uniformly, and each limiting length is at most
its assigned limit. Contract zero-length arcs. The limiting
image has $W=M$ and length at most one, hence exactly one
by scaling. Thus each remaining arc has its full limiting
length and constant speed almost everywhere. Its unit
tangent has bounded variation, by compactness in $L^1$ of
the unit tangents with the preceding uniform variation bound,
and passage to the limit in their primitives. This compactness
also follows directly by applying the monotone subsequence
selection theorem for bounded monotone functions to the
two terms in a Jordan decomposition of each coordinate.
Contracting edges and suppressing degree-two vertices
cannot increase the number of leaves.

We check that the abstract tree maps injectively. If two
distinct points have the same image, choose a differentiability
point of unit speed inside an edge on the path joining them,
using arclength. Remove an open interval of length $s$
centered at that point. The remaining image is connected
by the identified points. Its length is at most $1-s$ and
its convex hull is within $o(s)$ of the old hull since the
removed arc lies within $o(s)$ of the chord between its
ends. The volume loss is $o(s)$ by comparison with dilations
using a fixed inscribed ball. Scaling to length one would
increase volume for small $s$, impossible.

Every final leaf is the limit of an original leaf. Indeed
the connected group of contracted vertices above it has
only one outgoing edge, so contains an original leaf.
For each pair choose supporting planes through those two
leaves by Lemma~\ref{clique}. A subsequence of unit normals
converges and the limiting plane supports the hull at both
limiting points.

\section{The junction condition}
On each incident arc the outgoing unit tangent has a
one-sided limit by bounded variation. For two such limits
$u,v$ at a junction translated to the origin, suppose
$|u+v|>1$. Write $w=(u+v)/|u+v|$. Replace the first length
$s$ of both arcs by three segments from $\delta s w$ to
the origin and to the two cut points. For fixed $\delta>0$
the new cost divided by $s$ tends to
\[
           \delta+|u-\delta w|+|v-\delta w|.
\]
At zero this expression equals two with right derivative
$1-|u+v|<0$. Thus a fixed small $\delta$ saves a positive
multiple of $s$. The new hull contains both chords from
the origin. The discarded pieces stay within $o(s)$ of
these chords by the one-sided tangent limits. As in the
injectivity argument the volume cost is $o(s)$, contradicting
maximality after scaling.

Consequently every pair of outgoing tangents has scalar
product at most $-1/2$. For $d\ge3$ such vectors the squared
norm of their sum is at most $d(3-d)/2$. This forces $d=3$
and equality for all pairs, proving Theorem~\ref{main}.

\section{A numerical bound for variation}
The surface estimate can be sharpened. If $a_i$ are the
edge vectors, then
\[
 S_n\le\sum_{i<j}|a_i\times a_j|\le 1/\sqrt6 .
\]
Indeed grow the tree one edge at a time. In a projection
normal to $z$ the area gained is at most half the projected
length of the new edge times the old width perpendicular
to it. This follows by summing the triangles over visible
boundary edges, bounding their heights using the fact that
the new segment starts inside the old hull. More explicitly,
for a counterclockwise old boundary edge $b$ the outward
area contribution is at most half the positive part of
the planar determinant of the new edge with $b$. Summing
positive parts gives the stated width bound. For an old
segment this follows from triangle area directly.
Old width is at most the sum of the absolute transverse
components of earlier edges by connectivity. The projected
area is therefore bounded by
$\frac12\sum_{i<j}|z\cdot(a_i\times a_j)|$. Average as
before. For the second inequality take two independent
unit edge directions $U,V$ sampled with length weights.
Twice the sum is $\mathbb E|U\times V|$, whose square
is at most $1-\operatorname{tr}((\mathbb E UU^t)^2)\le2/3$
by the trace-one condition.

Thus along the selected subsequence the original leaf
count plus the sum of variations has upper limit at most
$3\sqrt2\pi$. This estimate refers to arcs before merging
at suppressed vertices. The same argument restricted to
polygonal paths, followed by inscribed approximation and
compactness, gives a maximizing unit-speed traversal for
the path problem with tangent variation at most
$3\sqrt2\pi-2$. In that argument length is traversal
length and no injectivity assertion is needed.

The file \texttt{Item20LeafClique.lean} checks the scalar
length transfer, graph counts and inequalities for shortening
and angles. The triangulation, compactness and geometric
arguments remain written proofs.

\end{document}